\documentclass[a4paper]{amsart}

\usepackage{a4wide}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{cite}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Isomorphic embeddings of L\string^p-spaces, 2 < p < infinity, associated with hyperfinite semifinite von Neumann algebras},
  pdfauthor={Chenhao Gao and Jinghao Huang},
  pdfkeywords={noncommutative L\string^p-space, isomorphic embedding, hyperfinite von Neumann algebra, Schatten class}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\D}{\mathcal D}
\newcommand{\M}{\mathcal M}
\newcommand{\N}{\mathcal N}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\PP}{\mathcal P}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\barot}{\mathbin{\overline\otimes}}
\newcommand{\emb}{\hookrightarrow}
\newcommand{\nemb}{\mathrel{\ooalign{\hfil$\hookrightarrow$\hfil\cr\hfil$/$\hfil\cr}}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\co}{co}

\title[Isomorphic embeddings of noncommutative $L^p$-spaces]
{Isomorphic embeddings of $L^p$-spaces, $2<p<\infty$,\\
associated with hyperfinite semifinite\\
von Neumann algebras}

\author[C. Gao]{Chenhao Gao}
\address{Institute for Advanced Study in Mathematics,
Harbin Institute of Technology,\newline Harbin 150001, China}
\email{chenhao.gao@stu.hit.edu.cn}
\author[J. Huang]{Jinghao Huang}
\address{Institute for Advanced Study in Mathematics,
Harbin Institute of Technology,\newline Harbin 150001, China}
\email{jinghao.huang@hit.edu.cn}

\subjclass[2020]{Primary 46L52, 46B03; Secondary 46L10, 47B10}
\keywords{Noncommutative $L^p$-space, isomorphic embedding, hyperfinite
von Neumann algebra, Schatten class}
\thanks{This work was supported by the National Natural Science Foundation
of China (grant nos.~12301160, 12471134 and 12671159).}
\date{}

\begin{document}
\raggedbottom

\begin{abstract}
For $1\le p<2$, Haagerup, Rosenthal and Sukochev determined the
isomorphic embedding relations among the separable infinite-dimensional
$L^p$-spaces associated with hyperfinite semifinite von Neumann algebras.
We prove that their embedding diagram remains valid for $2<p<\infty$.
Thus, we answer a long-standing question in the field.
We also show that if $L^p(\M)$ embeds isomorphically into
$L^p(\N)$ for some $2<p<\infty$ and $\N$ is semifinite, then $\M$ is
semifinite.
\end{abstract}

\maketitle

\section{Introduction}

All Banach spaces in the present paper are complex. Except in
Sections~\ref{positive} and~\ref{sec:semifinite},
we assume that all von Neumann algebras have separable preduals. We write
$X\emb Y$ if $X$ is linearly isomorphic to a closed subspace of $Y$,
and $X\nemb Y$ otherwise.

The isomorphic classification of classical $L^p$-spaces goes back to
Banach's monograph \cite[Chapter~XII]{Banach}. For each fixed $p$ with
$1\le p<\infty$ and $p\ne2$, every infinite-dimensional $L^p$-space over
a separable measure space is isomorphic to exactly one of the following
spaces (see \cite[Part~III]{Wojtaszczyk} and \cite[pp.~137--138, 164]{AK})
\[
 \ell^p \qquad\text{and}\qquad L^p(0,1).
\]

For $1\le p<\infty$, let $S^p$ be the Schatten--von Neumann class on
$\ell^2$ and let $S_n^p$ be the Schatten class of $n\times n$ matrices.
We set
\[
 K^p\coloneqq \Big(\bigoplus_{n=1}^{\infty}S_n^p\Big)_p,\qquad
 L^p\coloneqq L^p(0,1),\qquad L^p(X)\coloneqq L^p((0,1);X).
\]
Let $R$ be the hyperfinite type $\mathrm{II}_1$ factor with normalized trace $\tau$.
All direct sums in Figure~\ref{fig} below are taken in the $\ell^p$-sense.

Let $\M$ be an infinite-dimensional hyperfinite semifinite von Neumann
algebra. For $1\le p<\infty$, $p\ne2$,
Haagerup, Rosenthal and Sukochev announced in \cite[Theorem~8]{HRSA}
and proved in \cite[Theorem~5.1]{HRS} that $L^p(\M)$ is isomorphic to
precisely one of the thirteen spaces in Figure~\ref{fig}. For $1\le p<2$,
they also determined all isomorphic embedding relations among these spaces
\cite[Theorem~5.2 and Figure~1]{HRS}.
Sukochev and Xu \cite{SX} extended the latter result to $0<p<1$.

As mentioned in \cite[Introduction]{HRS}, the subspace structure of
$L^p$ is quite different in the two ranges $1\le p<2$ and $2<p<\infty$.
We quote Pisier and Xu \cite[p.~1509]{PX}.
\begin{quote}
\small
Theorem~10.5 solves the embedding problem for all spaces listed there
in the case of $p<2$. On the other hand, Corollary~10.3 provides some
partial solutions in the case of $p>2$. However, we do not know whether
Theorem~10.5 holds in full generality for $p>2$. Below we state three
of the most important cases left unsolved in Theorem~10.5.

\smallskip
\noindent\textsc{Problem 10.10.}\enspace
\emph{Let $p>2$, and let $(X,Y)$ be one of the three couples
$(L^p(K^p),S^p\oplus L^p)$, $(L^p(S^p),S^p\oplus L^p(K^p))$
and $(L^p(R),L^p(S^p))$. Does $X$ embed into $Y$?}
\end{quote}

Our main result extends \cite[Theorem~10.5]{PX} to $2<p<\infty$.

\begin{theorem}\label{main}
Let $2<p<\infty$ and let $X,Y$ be distinct spaces in Figure~\ref{fig}.
Then $X\emb Y$ if and only if there is a directed path from $X$ to $Y$
in Figure~\ref{fig}. In this case $X$ is linearly isometric to a subspace
of $Y$.
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=2.3cm,y=-1.02cm,
 every node/.style={inner sep=2.8pt},
 arr/.style={-{Stealth[length=4pt,width=3.8pt]},line width=.48pt,
             shorten >=1pt,shorten <=1pt}]
\node (o)  at ( 0,0) {$\ell^p$};
\node (k)  at (-1,1) {$K^p$};
\node (l)  at ( 1,1) {$L^p$};
\node (s)  at (-2,2) {$S^p$};
\node (kl) at ( 0,2) {$K^p\oplus_p L^p$};
\node (sl) at (-1,3) {$S^p\oplus_p L^p$};
\node (d)  at ( 1,3) {$L^p(K^p)$};
\node (sd) at ( 0,4) {$S^p\oplus_p L^p(K^p)$};
\node (f)  at ( 2,4) {$L^p(R)$};
\node (e)  at (-1,5) {$L^p(S^p)$};
\node (sf) at ( 1,5) {$S^p\oplus_p L^p(R)$};
\node (ef) at ( 0,6) {$L^p(S^p)\oplus_p L^p(R)$};
\node (g)  at ( 0,7) {$L^p(R\barot B(\ell^2))$};
\foreach \a/\b in {o/k,o/l,k/s,k/kl,l/kl,s/sl,kl/sl,kl/d,sl/sd,d/sd,d/f,sd/e,sd/sf,f/sf,e/ef,sf/ef,ef/g}
  \draw[arr] (\a) -- (\b);
\end{tikzpicture}
\caption{Isomorphic embeddings of noncommutative $L^p$-spaces.
An arrow from $X$ to $Y$ means that $X\emb Y$.}\label{fig}
\end{figure}

In particular, for $2<p<\infty$ we have
\begin{align*}
 L^p(K^p)&\nemb S^p\oplus L^p,\\
 L^p(S^p)&\nemb S^p\oplus L^p(K^p),\\
 L^p(R)&\nemb L^p(S^p).
\end{align*}
This answers Problem~10.10 of Pisier and Xu.

Sukochev \cite{SI} proved that the nine spaces arising in the case of
type~I von Neumann algebras are pairwise non-isomorphic for $p=1$.
For $1<p<\infty$, $p\ne2$,
the only pair for which he left the isomorphism question open was
the second pair in Problem~10.10.

The non-embedding $L^p\nemb S^p$ is due to Arazy and Lindenstrauss
\cite[Theorem~6]{AL}. For $2<p<\infty$, Sukochev \cite{S}
proved that $S^p\nemb L^p(\N)$ for every finite von Neumann algebra
$\N$. To prove Theorem~\ref{main}, we need the following two
non-embeddings involving direct sums. For $1\le p<2$, the corresponding
results were announced by Haagerup, Rosenthal and Sukochev
\cite[Theorems~5 and~7]{HRSA} (see also
\cite[Theorems~12 and~14]{Ssurvey}).

\begin{theorem}\label{finite-summand}
Let $2<p<\infty$ and let $\N$ be a von Neumann algebra equipped with
a faithful normal tracial state. Then
\begin{align}
 L^p(S^p)&\nemb S^p\oplus L^p(\N),\label{typeI}\\
 L^p(R\barot B(\ell^2))&\nemb L^p(S^p)\oplus L^p(\N).
 \label{typeII}
\end{align}
\end{theorem}

For $\N=R$, \eqref{typeI} settles the second case of Problem~10.10 since
$L^p(K^p)\emb L^p(R)$, and \eqref{typeII} distinguishes the last two spaces
in Figure~\ref{fig}.

The key step in our proofs is to associate to each
isomorphic embedding $T:L^p(\M)\emb L^p(\N)$, $2<p<\infty$, a bounded
positive linear operator
\[
 \Phi\colon L^{p/2}(\M)\to L^{p/2}(\N)
\]
bounded below on the positive cone of $L^{p/2}(\M)$, where $\M$ is
hyperfinite and $\N$ is semifinite (see Proposition~\ref{positive-map}
below). This construction applies also when $\M$ is of
type~$\mathrm{III}$.

Several authors have asked, in various forms, whether $\M$ must be
semifinite if $L^p(\M)\emb L^p(\N)$ for some semifinite von Neumann
algebra $\N$ (see \cite[p.~695]{HRSA}, \cite[p.~5]{HRS},
\cite[Problem~2]{ORS} and \cite[Problem~10.9]{PX}).
It was recently proven in \cite[Theorem~1.1 and Corollary~5.3]{HS}
that $\M$ must be semifinite for $0<p<2$. As a consequence, the same
conclusion holds for $2<p<\infty$ provided that the range of the
embedding is complemented. In the last section we remove the assumption
of complementability. More precisely, for $2<p<\infty$, we prove
that if $\N$ is semifinite and $L^p(\M)\emb L^p(\N)$, then $\M$ is
semifinite (see Theorem~\ref{thm:semifinite} below).

For further results on isomorphic embeddings between noncommutative
$L^p$-spaces, see \cite{HJSZ,HJSZiso,HPS,HSZiso,Junge,JP,JSZ,Rand}.

\section{A positive operator associated with an isomorphic embedding}\label{positive}

Hern\'andez and Kalton \cite[Section~4]{HK} call a positive linear operator
between quasi-Banach lattices a \emph{cone-embedding} if it is bounded
below on the positive cone of its domain. Under the hypotheses of
\cite[Theorem~6.8]{HK}, they proved that an isomorphic embedding
$X\emb Y$ gives rise to a cone-embedding of $X_{1/2}$ into $Y_{1/2}$.
Proposition~\ref{positive-map} below gives a noncommutative analogue
of this result for $L^p$-spaces, $2<p<\infty$.

For a von Neumann algebra $\M$ and $1\le r<\infty$,
we denote by $L^r(\M)$ the Haagerup $L^r$-space. If $\M$ is equipped
with a faithful normal semifinite trace $\tau$, we identify $L^r(\M)$
with the tracial space $L^r(\M,\tau)$ with norm
$\|x\|_r\coloneqq \tau(|x|^r)^{1/r}$. We refer to \cite{PX} and
\cite[Section~1.2]{HJX} for the basic properties of these spaces.

We use the canonical trace $\Tr$ on $B(\ell^2)$ and on the algebra
$M_n$ of $n\times n$ matrices. On tensor products of
semifinite von Neumann algebras we use the product trace.
For semifinite $\M$, we use the isometric identification
(see \cite[pp.~1483 and~1506]{PX})
\[
 L^r(L^r(\M))=L^r(L^\infty(0,1)\barot\M).
\]

Fix $2<p<\infty$. By the noncommutative Khintchine
inequality of Lust-Piquard and Pisier \cite{LP}
(see also \cite[Theorem~6.1(i)]{PX}), there is a constant $B_p>0$
such that, for every finite sequence $(y_k)$ in $L^p(\N)$, we have
\begin{equation}\label{kh}
 \left(\E\norm{\sum_k\varepsilon_k y_k}_p^p\right)^{2/p}
 \le B_p^2\max\left\{\norm{\sum_k y_k y_k^*}_{p/2},
                      \norm{\sum_k y_k^* y_k}_{p/2}\right\}.
\end{equation}
Here $(\varepsilon_k)$ is a sequence of independent Rademacher
random variables and $\N$ is a semifinite von Neumann algebra.

Let $T:L^p(\M)\to L^p(\N)$ be an isomorphic embedding. For each
$a\in L^{p/2}(\M)_+$, \eqref{kh} gives a lower bound for the $L^{p/2}$-norm
on the closed convex hull
\begin{equation}\label{convex-hull}
 \mathcal C_a\coloneqq \overline{\co}\,\bigl\{(Tx)(Tx)^*+(Tx)^*(Tx):
 x\in L^p(\M),\ xx^*=a\bigr\}.
\end{equation}
If $xx^*=a$, then $(xu)(xu)^*=a$ for every $u\in\U(\M)$.

\begin{proposition}\label{positive-map}
Let $2<p<\infty$ and let $\M$ and $\N$ be von Neumann
algebras with $\M$ hyperfinite (not necessarily semifinite) and
$\N$ semifinite.
Suppose that $T:L^p(\M)\to L^p(\N)$
is a bounded linear operator satisfying
\[
 \|Tx\|_p\ge c\|x\|_p,\qquad x\in L^p(\M),
\]
for some $c>0$. Then there exists a bounded positive linear operator
$\Phi:L^{p/2}(\M)\to L^{p/2}(\N)$ such that
\begin{equation}\label{cone}
 \frac{c^2}{B_p^2}\|a\|_{p/2}\le\|\Phi(a)\|_{p/2}
 \le 2\|T\|^2\|a\|_{p/2},\qquad a\in L^{p/2}(\M)_+,
\end{equation}
where $B_p$ is the constant in the noncommutative Khintchine
inequality \eqref{kh}.
\end{proposition}

\begin{proof}
\textbf{Step 1. Estimates on the closed convex hull~$\mathcal C_a$.}
For $x\in L^p(\M)$, put $H(x)\coloneqq (Tx)(Tx)^*+(Tx)^*(Tx)$.
For $a\in L^{p/2}(\M)_+$, let $\mathcal C_a$ be as defined in
\eqref{convex-hull}, with the closure taken in the norm of $L^{p/2}(\N)$.
We first show that
\begin{equation}\label{convex}
 \frac{c^2}{B_p^2}\|a\|_{p/2}\le\|h\|_{p/2}\le 2\|T\|^2\|a\|_{p/2},
 \qquad h\in\mathcal C_a.
\end{equation}
The upper estimate follows from $\|x\|_p^2=\|xx^*\|_{p/2}$.
Indeed, for every $x\in L^p(\M)$ with $xx^*=a$, we have
\begin{align*}
 \|H(x)\|_{p/2}
 &\le \|(Tx)(Tx)^*\|_{p/2}+\|(Tx)^*(Tx)\|_{p/2}
 =2\|Tx\|_p^2\\
 &\le 2\|T\|^2\|x\|_p^2
 =2\|T\|^2\|a\|_{p/2}.
\end{align*}
By convexity and continuity of the norm, the upper bound holds
for every $h\in\mathcal C_a$.

To prove the lower estimate, let $x_1,\ldots,x_m\in L^p(\M)$
satisfy $x_kx_k^*=a$ for every $1\le k\le m$. Let $\lambda_k\ge0$
and $\sum_{k=1}^m\lambda_k=1$. We set
\[
 h\coloneqq \sum_{k=1}^m\lambda_k H(x_k),\qquad
 z\coloneqq \sum_{k=1}^m\varepsilon_k\lambda_k^{1/2}x_k.
\]
In particular,
\[
 \E(zz^*)
 =\sum_{j,k=1}^m \lambda_j^{1/2}\lambda_k^{1/2}
   \E(\varepsilon_j\varepsilon_k)x_jx_k^*
 =\sum_{k=1}^m\lambda_k x_kx_k^*
 =\Big(\sum_{k=1}^m\lambda_k\Big)a=a.
\]
It follows that
\begin{align*}
 c^2\|a\|_{p/2}
 &\quad\le\quad c^2\E\|z\|_p^2
 \overset{\|Tz\|_p\ge c\|z\|_p}{\le} \E\|Tz\|_p^2
 \overset{\text{H\"older}}{\le} \big(\E\|Tz\|_p^p\big)^{2/p}\\
 &\quad\overset{\mathclap{\text{\eqref{kh}}}}{\le}\quad B_p^2\max\left\{
 \norm{\sum_{k=1}^m\lambda_k(Tx_k)(Tx_k)^*}_{p/2},
 \norm{\sum_{k=1}^m\lambda_k(Tx_k)^*(Tx_k)}_{p/2}\right\}\\
 &\quad\overset{\mathclap{\text{definition of }h}}{\le}\quad B_p^2\|h\|_{p/2}.
\end{align*}
This proves \eqref{convex}.

\textbf{Step 2. Averaging over unitary groups.}
By hyperfiniteness, there is an increasing net $(F_\alpha)$ of
finite-dimensional unital $*$-subalgebras of $\M$ whose union is
ultraweakly dense in $\M$.
For $x,y\in L^p(\M)$, put
\[
 V_\alpha(x,y)\coloneqq\int_{\U(F_\alpha)}
 \big[T(xu)T(yu)^*+T(yu)^*T(xu)\big]\,d\mu_\alpha(u),
\]
where $\mu_\alpha$ is the normalized Haar measure on $\U(F_\alpha)$.
Since $\mu_\alpha$ is a probability measure, we have
\begin{align*}
 \|V_\alpha(x,y)\|_{p/2}
 &\le \int_{\U(F_\alpha)}
 \big(\|T(xu)T(yu)^*\|_{p/2}+\|T(yu)^*T(xu)\|_{p/2}\big)\,d\mu_\alpha(u)\\
 &\overset{\mathclap{\text{H\"older}}}{\le}\;2\int_{\U(F_\alpha)}
 \|T(xu)\|_p\,\|T(yu)\|_p\,d\mu_\alpha(u)\\
 &\le 2\|T\|^2\int_{\U(F_\alpha)}
 \|xu\|_p\,\|yu\|_p\,d\mu_\alpha(u)
 =2\|T\|^2\|x\|_p\|y\|_p.
\end{align*}
Moreover, since $(xu)(xu)^*=xx^*$, we have
\[
 V_\alpha(x,x)=\int_{\U(F_\alpha)}H(xu)\,d\mu_\alpha(u)
 \in\mathcal C_{xx^*}.
\]

\textbf{Step 3. Passing to a weak limit of $V_\alpha$.}
By the estimate in Step~2, the reflexivity of $L^{p/2}(\N)$, and
Tychonoff's theorem (see \cite[Theorem~37.3, p.~234]{Munkres}),
there exists a subnet $(V_{\alpha_\beta})$ such that
\[
 V_{\alpha_\beta}(x,y)\longrightarrow V(x,y)
 \quad\text{weakly in }L^{p/2}(\N)
\]
for all $x,y\in L^p(\M)$. The limit $V$ is linear in the first variable and conjugate linear
in the second. By weak lower semicontinuity of the norm and weak
closedness of the closed convex set $\mathcal C_{xx^*}$, we have
\begin{equation}\label{V-bound}
 \|V(x,y)\|_{p/2}\le 2\|T\|^2\|x\|_p\|y\|_p,\qquad
 V(x,x)\in\mathcal C_{xx^*}.
\end{equation}

\textbf{Step 4.}
If $b\in\U(F_\gamma)$ and $\alpha\ge\gamma$, the left invariance
of $\mu_\alpha$ gives $V_\alpha(xb,y)=V_\alpha(x,yb^*)$.
Since the unitaries span $F_\gamma$ (see
\cite[Proposition~II.3.2.12, p.~70]{Blackadar}), the identity holds
for every $b\in F_\gamma$. Passing to the limit, we obtain
\begin{equation}\label{balance}
 V(xb,y)=V(x,yb^*),\qquad b\in\bigcup_\gamma F_\gamma.
\end{equation}
For fixed $x,y\in L^p(\M)$, the maps $b\mapsto xb$ and $b\mapsto yb^*$
are continuous from $\M$ with the ultraweak topology into $L^p(\M)$
with the weak topology (cf.~\cite[proof of Proposition~5.10, p.~33]{LX}).
By \eqref{V-bound}, the linear map $x\mapsto V(x,y)$ for fixed $y$
and the conjugate linear map $y\mapsto V(x,y)$ for fixed $x$ are
bounded. Hence, both maps are weakly continuous (see \cite[Chapter~II, p.~12]{Diestel}).
Thus, \eqref{balance} holds
for every $b\in\M$ by ultraweak density of $\bigcup_\gamma F_\gamma$ in $\M$.

\textbf{Step 5. Construction of $\Phi$.}
We claim that $\sum_{i=1}^k V(x_i,y_i)=0$ whenever
\begin{equation}\label{zero-product-sum}
 \sum_{i=1}^k x_i y_i^*=0,\qquad x_i,y_i\in L^p(\M),\quad 1\le i\le k.
\end{equation}
Indeed, put $X\coloneqq\sum_{i=1}^k e_{1i}\otimes x_i$ and
$d\coloneqq(\sum_{i=1}^k x_ix_i^*)^{1/2}$. In the polar decomposition
$X=|X^*|u$, the partial isometry $u$ belongs to $M_k\barot\M$
(see \cite[Section~1.2]{HJX}). Let $b_i\coloneqq u_{1i}\in\M$ be the
$(1,i)$ entry of $u$. Since $|X^*|=e_{11}\otimes d$ and
$uu^*=e_{11}\otimes s(d)$, where $s(d)$ is the support projection of $d$,
the $(1,i)$ entries of $X=|X^*|u$ and $u=(uu^*)u$ give
\[
 x_i=db_i,\qquad s(d)b_i=b_i,\qquad 1\le i\le k.
\]
Set $z\coloneqq\sum_{i=1}^k y_i b_i^*$. Then
\[
 dz^*=\sum_{i=1}^k x_i y_i^*
 \overset{\text{\eqref{zero-product-sum}}}{=}0,\qquad s(d)z^*=z^*.
\]
Hence, $s(d)z^*=0$ and $z=0$.
By \eqref{balance}, we have
\[
 \sum_{i=1}^k V(x_i,y_i)=\sum_{i=1}^k V(d,y_i b_i^*)=V(d,z)=0.
\]
Every $a\in L^{p/2}(\M)$ with polar decomposition $a=v|a|$ admits the
factorization
\begin{equation}\label{polar-factorization}
 a=xy^*,\qquad x\coloneqq v|a|^{1/2},\qquad y\coloneqq |a|^{1/2},
 \qquad \|x\|_p\|y\|_p=\|a\|_{p/2}.
\end{equation}
Our claim shows that the assignment
\[
 \Phi(xy^*)\coloneqq V(x,y),\qquad x,y\in L^p(\M),
\]
is well defined and linear.\footnote{If $xy^*=x'(y')^*$,
applying the claim to $xy^*+(-x')(y')^*=0$ gives $V(x,y)=V(x',y')$.
For linearity, let $a_i=x_i y_i^*$ for $i=1,2$ and $\lambda,\mu\in\C$.
By \eqref{polar-factorization}, write $\lambda a_1+\mu a_2=xy^*$.
Applying the claim to $(\lambda x_1)y_1^*+(\mu x_2)y_2^*+(-x)y^*=0$
and using the linearity of $V$ in its first variable, we obtain
\[
 \Phi(\lambda a_1+\mu a_2)=V(x,y)
 =\lambda V(x_1,y_1)+\mu V(x_2,y_2)
 =\lambda\Phi(a_1)+\mu\Phi(a_2).
\]}
By \eqref{V-bound} and \eqref{polar-factorization},
$\|\Phi(a)\|_{p/2}\le 2\|T\|^2\|a\|_{p/2}$ for all $a\in L^{p/2}(\M)$.
For $a\in L^{p/2}(\M)_+$, \eqref{V-bound} gives
\[
 \Phi(a)=V(a^{1/2},a^{1/2})\in\mathcal C_a\subset L^{p/2}(\N)_+.
\]
This proves positivity and, by \eqref{convex}, the estimate
\eqref{cone}.
\end{proof}

\section{Positive operators bounded below on the positive cone}\label{estimates}

Throughout this section, $2<p<\infty$. We first recall three elementary
inequalities. If $a_1,\ldots,a_n\in L^{p/2}(\M)_+$, then
\begin{equation}\label{sum}
 \sum_{k=1}^n\|a_k\|_{p/2}^{p/2}\le\norm{\sum_{k=1}^n a_k}_{p/2}^{p/2}.
\end{equation}
For $n=2$, this follows from \cite[Proposition~4.6(ii)]{FK} applied to
the convex function $f(t)\coloneqq t^{p/2}$ on $[0,\infty)$.

Let $a\in L^{p/2}(\M)_+$ and let $e\in\M$ be a projection. Set $e^\perp\coloneqq 1-e$.
Since $2(eae+e^\perp ae^\perp)-a=(e-e^\perp)a(e-e^\perp)\ge0$, we have
\begin{equation}\label{compression}
 \|a\|_{p/2}^{p/2}\le 2^{p/2}\big(\|eae\|_{p/2}^{p/2}+\|e^\perp ae^\perp\|_{p/2}^{p/2}\big).
\end{equation}
We also use the following inequality (see \cite[Corollary~4]{Bik},
\cite{CMS} and \cite[Lemma~4.2]{HSZ}):
\begin{equation}\label{order}
 a\ge 0,\quad -a\le b\le a\quad\Longrightarrow\quad \|b\|_r\le\|a\|_r,
 \quad a,b\in L^r(\M)_{\rm sa},\quad 1\le r<\infty.
\end{equation}

\begin{lemma}\label{finite}
Let $\N$ be a von Neumann algebra equipped with a faithful normal
tracial state $\tau$. If $T:S^{p/2}\to L^{p/2}(\N)$ is a bounded positive
linear operator, then
\[
 \inf\{\|Tf\|_{p/2}:f\text{ is a rank-one projection on }\ell^2\}=0.
\]
\end{lemma}

\begin{proof}
Let $(e_{ij})_{i,j\ge1}$ be the standard matrix units in $B(\ell^2)$.
For $i\ne j$, we set
\[
 a_i\coloneqq T(e_{ii}),\qquad b_{ij}\coloneqq T(e_{ij}+e_{ji}).
\]
Since $(e_{jj})_{j\ge1}$ is isometrically equivalent to the unit vector
basis of $\ell^{p/2}$, it is weakly null in $S^{p/2}$. Hence, $(a_j)_{j\ge1}$
is weakly null in $L^{p/2}(\N)$. By positivity of $a_j$ and finiteness of
$\tau$, we have $\|a_j\|_1=\tau(a_j)\to0$.

We claim that, for every fixed $i\ge1$,
\begin{equation}\label{off}
 \lim_{j\to\infty}\|b_{ij}\|_{p/2}=0.
\end{equation}
Indeed, for every $t>0$, the operators
$te_{ii}+t^{-1}e_{jj}\pm(e_{ij}+e_{ji})$ are positive. It follows that
\begin{equation}\label{two}
 \pm b_{ij}\le t a_i+t^{-1}a_j.
\end{equation}
By \eqref{order}, we obtain
\[
 \|b_{ij}\|_1\le\inf_{t>0}\big(t\|a_i\|_1+t^{-1}\|a_j\|_1\big)
 =2\|a_i\|_1^{1/2}\|a_j\|_1^{1/2}\xrightarrow{j\to\infty}0.
\]
Set $p_j\coloneqq \one_{(1,\infty)}(|b_{ij}|)$. Then
$\tau(p_j)\le\|b_{ij}\|_1\to0$ as $j\to\infty$.
Compressing \eqref{two} by $p_j$ and applying \eqref{order}, we have
\begin{align*}
 \|p_j b_{ij}p_j\|_{p/2}
 &\le\inf_{t>0}\big(t\|p_j a_i p_j\|_{p/2}+t^{-1}\|p_j a_j p_j\|_{p/2}\big)\\
 &=2\|p_j a_i p_j\|_{p/2}^{1/2}\|p_j a_j p_j\|_{p/2}^{1/2}\\
 &\le 2\|p_j a_i p_j\|_{p/2}^{1/2}\|a_j\|_{p/2}^{1/2}
 =2\|p_j a_i p_j\|_{p/2}^{1/2}\|T(e_{jj})\|_{p/2}^{1/2}\\
 &\le 2\|p_j a_i p_j\|_{p/2}^{1/2}\|T\|^{1/2}.
\end{align*}
For every $a\in\N$, we have
\begin{align*}
 \|p_j a_i p_j\|_{p/2}
 &\le \|p_j(a_i-a)p_j\|_{p/2}+\|p_j a p_j\|_{p/2}\\
 &\le \|a_i-a\|_{p/2}+\|a\|_\infty\|p_j\|_{p/2}\\
 &=\|a_i-a\|_{p/2}+\|a\|_\infty\tau(p_j)^{2/p}.
\end{align*}
Since $\N$ is dense in $L^{p/2}(\N)$, we have
$\|p_j a_i p_j\|_{p/2}\to0$ as $j\to\infty$ for each fixed $i\ge1$.
Hence, $\|p_j b_{ij}p_j\|_{p/2}\to0$ as $j\to\infty$. This, together with
$\|p_j^\perp b_{ij}\|_{p/2}^{p/2}\le\|b_{ij}\|_1\to0$ as $j\to\infty$,
proves \eqref{off}, since $p_j$ commutes with $b_{ij}$ and, hence,
$b_{ij}=p_j b_{ij}p_j+p_j^\perp b_{ij}$.

Fix $n\ge2$. By \eqref{off}, we can choose $i_1<\cdots<i_n$ such that
$\|b_{i_k i_l}\|_{p/2}\le n^{-2}$ whenever $1\le k<l\le n$. Then
$f_n\coloneqq n^{-1}\sum_{k,l=1}^n e_{i_k i_l}$ is a rank-one projection and
\[
 \|Tf_n\|_{p/2}
 \le\frac{\|T\|}{n}\norm{\sum_{k=1}^n e_{i_k i_k}}_{p/2}
       +\frac1n\sum_{k<l}\|b_{i_k i_l}\|_{p/2}
 \le\|T\|n^{2/p-1}+\frac{1}{2n}.
\]
Since $p>2$, the proof follows by taking $n\to\infty$.
\end{proof}

We next consider positive operators with values in $L^{p/2}(S^{p/2})$.
We begin with an estimate for positive linear functionals on $M_n$.
Let $\sigma$ denote the normalized surface measure on the unit sphere
of $\C^n$,
\[
 \mathbb S^{2n-1}\coloneqq\{z\in\C^n:\|z\|_2=1\}.
\]
Let $\mu_n$ be the normalized Haar measure on $\U(M_n)$ and
let $(e_j)_{j=1}^n$ be the standard basis of $\C^n$. The image of $\mu_n$
under $u\mapsto ue_1$ is $\sigma$ (see \cite[Section~B.3, p.~313]{AS}).
Since right multiplication by a permutation matrix preserves $\mu_n$,
we have, for every $1\le j\le n$ and every Borel set $A\subseteq\mathbb S^{2n-1}$,
\begin{equation}\label{haar-column}
 \sigma(A)=\mu_n\bigl(\{u\in\U(M_n):ue_j\in A\}\bigr).
\end{equation}
We write $\Gamma$ for Euler's gamma function,
\[
 \Gamma(s)\coloneqq\int_0^\infty t^{s-1}e^{-t}\,dt,\qquad s>0.
\]

\begin{lemma}\label{scalar-moment}
Let $\varphi$ be a positive linear functional on $M_n$ and let $v$
be uniformly distributed on $\mathbb S^{2n-1}$. Then
\begin{equation}\label{scalar}
 \E_v\big(\varphi(vv^*)^{p/2}\big)
 \le\Gamma(p/2+1)n^{-p/2}\varphi(1_{M_n})^{p/2}.
\end{equation}
\end{lemma}

\begin{proof}
We may assume that $\varphi\ne0$ and normalize $\varphi(1_{M_n})=1$.
The density matrix of $\varphi$ is the unique $D\in(M_n)_+$ such that
$\varphi(x)=\Tr(Dx)$ for all $x\in M_n$ (see \cite[Theorem~2.7]{Landsman}).
In particular,
$\Tr(D)=\varphi(1_{M_n})=1$. Write
$D=\sum_{k=1}^n\lambda_k\eta_k\eta_k^*$, where $(\eta_k)_{k=1}^n$
is an orthonormal basis of eigenvectors of $D$. Denote by
$v_k\coloneqq\eta_k^*v\in\C$ the $k$th coordinate of $v$ in this basis.
Then
\[
 \varphi(vv^*)=\Tr(Dvv^*)=v^*Dv=\sum_{k=1}^n\lambda_k|v_k|^2.
\]
Since $\lambda_k\ge0$ and
$\sum_{k=1}^n\lambda_k=1$, Jensen's inequality
(see \cite[Section~3.1.8, p.~77]{BV}) and the unitary invariance of
the distribution of $v$ give
\[
 \E_v\big(\varphi(vv^*)^{p/2}\big)
 =\E_v\left(\sum_{k=1}^n\lambda_k|v_k|^2\right)^{p/2}
 \overset{\text{Jensen}}{\le} \sum_{k=1}^n\lambda_k\E_v|v_k|^p=\E_v|v_1|^p.
\]
Let $g\coloneqq (g_k)_{k=1}^n$ have independent standard complex Gaussian
coordinates (see \cite[Appendix~A, Sections~A.1 and~A.2]{AS}).\footnote{Each $g_k$ has density $\pi^{-1}e^{-|z|^2}$ with
respect to planar Lebesgue measure $dA(z)=dx\,dy=r\,dr\,d\theta$ on
$\C$, where $z=x+iy=re^{i\theta}$. Setting $t\coloneqq r^2$, we see
that $|g_k|^2$ has density $e^{-t}$ on $(0,\infty)$ and that
\[
 \begin{aligned}
 \E_g|g_k|^2
 &=\frac{1}{\pi}\int_{\C}|z|^2e^{-|z|^2}\,dA(z)
 =\frac{1}{\pi}\int_0^{2\pi}\int_0^\infty r^3e^{-r^2}\,dr\,d\theta\\
 &=2\int_0^\infty r^3e^{-r^2}\,dr
 =\int_0^\infty t e^{-t}\,dt=1.
 \end{aligned}
\]
In particular, $\E_g\|g\|_2^2
=\E_g\left(\sum_{k=1}^n|g_k|^2\right)
=\sum_{k=1}^n\E_g|g_k|^2=n$.}
By \cite[Section~A.2, p.~308]{AS}, $g/\|g\|_2$ has the same distribution
as $v$ and is independent of $\|g\|_2$. Hence, \eqref{scalar} follows from
\[
 \E_v|v_1|^p
 =\frac{\E_g|g_1|^p}{\E_g\|g\|_2^p}
 \overset{\text{Jensen}}{\le}
 \frac{\int_0^\infty t^{p/2}e^{-t}\,dt}{(\E_g\|g\|_2^2)^{p/2}}
 =\frac{\Gamma(p/2+1)}{n^{p/2}}.\qedhere
\]
\end{proof}

Recall that a random unitary matrix $u\in M_n$ is \emph{Haar-distributed}
if its distribution is $\mu_n$.
Equivalently, $wu$ has the same distribution as $u$ for every
$w\in\U(M_n)$ (see \cite[Theorem~1.4 and the discussion on p.~8]{Meckes}).
For $1\le j\le n$, the $j$th column of $u=(u_{kl})_{k,l=1}^n$ is
\[
 \xi_j\coloneqq ue_j=(u_{1j},\ldots,u_{nj})^{\mathsf T},
 \qquad ue_{jj}u^*=(ue_j)(ue_j)^*=\xi_j\xi_j^*.
\]
Since $w\xi_j$ has the same distribution as $\xi_j$ for every
$w\in\U(M_n)$, each $\xi_j$ is uniformly distributed on $\mathbb S^{2n-1}$.
That is, $\mathbb P(\xi_j\in A)=\sigma(A)$ for every Borel set
$A\subseteq\mathbb S^{2n-1}$.

\begin{lemma}\label{moment}
Let $T:M_n\to L^{p/2}(S_m^{p/2})$ be a positive linear operator. Let $u$
be a Haar-distributed unitary matrix in $M_n$ and set $f_j\coloneqq ue_{jj}u^*$
for $1\le j\le n$. Then
\begin{equation}\label{haar}
 \E_u\sum_{j=1}^n\|Tf_j\|_{p/2}^{p/2}
 \le \Gamma(p/2+1)n^{1-p/2}m^{p/2-1}\|T(1_{M_n})\|_{p/2}^{p/2},
\end{equation}
where $\E_u$ denotes expectation with respect to the normalized Haar
measure $\mu_n$ on $\U(M_n)$. That is,
$\E_u\sum_{j=1}^n\|Tf_j\|_{p/2}^{p/2}
=\int_{\U(M_n)}\sum_{j=1}^n\|T(ue_{jj}u^*)\|_{p/2}^{p/2}\,d\mu_n(u)$.
\end{lemma}

\begin{proof}
For $1\le k,l\le n$, choose a representative $F_{kl}$ of $T(e_{kl})$
in $L^{p/2}(S_m^{p/2})$. For $s\in(0,1)$, set
\[
 T_s(a)\coloneqq\sum_{k,l=1}^n a_{kl}F_{kl}(s),
 \qquad a=(a_{kl})\in M_n.
\]
Then $s\mapsto T_s(a)$ represents $Ta$. By considering a countable dense
subset of $(M_n)_+$, we see that $T_s:M_n\to M_m$ is a positive operator
for almost every $s\in(0,1)$.

Fix such an $s$ and let $1\le j\le n$. Since the $j$th column
$\xi_j=ue_j$ of $u$ is uniformly distributed on $\mathbb S^{2n-1}$
(see the discussion before the lemma), we have
\begin{align*}
 \E_u\|T_s(f_j)\|_{S_m^{p/2}}^{p/2}
 &=\E_u\|T_s(ue_{jj}u^*)\|_{S_m^{p/2}}^{p/2}\\
 &=\int_{\U(M_n)}\|T_s((ue_j)(ue_j)^*)\|_{S_m^{p/2}}^{p/2}\,d\mu_n(u)\\
 &\overset{\text{\eqref{haar-column}}}{=}
 \int_{\mathbb S^{2n-1}}\|T_s(vv^*)\|_{S_m^{p/2}}^{p/2}\,d\sigma(v)\\
 &=\E_v\|T_s(vv^*)\|_{S_m^{p/2}}^{p/2}.
\end{align*}
For every $b\in(M_m)_+$, we have
\begin{equation}\label{trace-bound}
 \|b\|_{S_m^{p/2}}\le\Tr(b)
 \overset{\text{H\"older}}{\le}
 \|1_{M_m}\|_{S_m^{p/(p-2)}}\|b\|_{S_m^{p/2}}
 =m^{1-2/p}\|b\|_{S_m^{p/2}}.
\end{equation}
Using these inequalities and applying Lemma~\ref{scalar-moment} to the
positive linear functional $\varphi_s(a)\coloneqq\Tr(T_s(a))$ on $M_n$,
we obtain
\begin{equation}\label{haar-pointwise}
\begin{aligned}
 \E_u\|T_s(f_j)\|_{S_m^{p/2}}^{p/2}
 &=\E_v\|T_s(vv^*)\|_{S_m^{p/2}}^{p/2}\\
 &\le \E_v\Bigl[\bigl(\Tr(T_s(vv^*))\bigr)^{p/2}\Bigr]\\
 &=\E_v\bigl(\varphi_s(vv^*)^{p/2}\bigr)\\
 &\overset{\text{\eqref{scalar}}}{\le}
 \Gamma(p/2+1)n^{-p/2}\varphi_s(1_{M_n})^{p/2}\\
 &=\Gamma(p/2+1)n^{-p/2}\bigl(\Tr(T_s(1_{M_n}))\bigr)^{p/2}\\
 &\overset{\text{\eqref{trace-bound}}}{\le}
 \Gamma(p/2+1)n^{-p/2}m^{p/2-1}\|T_s(1_{M_n})\|_{S_m^{p/2}}^{p/2}.
\end{aligned}
\end{equation}
Finally, by Tonelli's theorem and the preceding estimates, we obtain
\begin{align*}
 \E_u\sum_{j=1}^n\|Tf_j\|_{p/2}^{p/2}
 &=\sum_{j=1}^n\int_0^1
 \E_u\|T_s(ue_{jj}u^*)\|_{S_m^{p/2}}^{p/2}\,ds\\
 &\overset{\text{\eqref{haar-pointwise}}}{\le}
 n\Gamma(p/2+1)n^{-p/2}m^{p/2-1}
 \int_0^1\|T_s(1_{M_n})\|_{S_m^{p/2}}^{p/2}\,ds\\
 &=\Gamma(p/2+1)n^{1-p/2}m^{p/2-1}
 \|T(1_{M_n})\|_{p/2}^{p/2}.
\end{align*}
This proves \eqref{haar}.
\end{proof}

For $p/2\ne 2$, it follows from McCarthy \cite{McCarthy}
(see also \cite[Theorem~5.6(e) and the subsequent remark]{GL},
\cite[Theorem~2.1(C) and Remark~2.3]{PisierLUST} and
\cite[Theorem~2]{Ssurvey}) that $K^{p/2}\nemb L^{p/2}$.
The same conclusion follows from Gillespie's criterion \cite{Gillespie}.
Equivalently, every bounded linear operator $T:K^{p/2}\to L^{p/2}$
satisfies
\[
 \inf\{\|Tx\|_{p/2}:x\in K^{p/2},\ \|x\|_{p/2}=1\}=0.
\]
The following corollary shows that if $T$ is positive, the infimum
remains zero when restricted to the positive part of the unit sphere.
This conclusion holds also for $p=4$.

\begin{corollary}\label{K}
Let $2<p<\infty$ and let $T:K^{p/2}\to L^{p/2}$ be a bounded positive
linear operator. Then
\[
 \inf\{\|Tx\|_{p/2}:x\in(K^{p/2})_+,\ \|x\|_{p/2}=1\}=0.
\]
\end{corollary}

\begin{proof}
Apply Lemma~\ref{moment} with $m=1$ to the restriction of $T$ to
the $n$th summand of $K^{p/2}$. Since the trace on $M_n$ is the canonical
trace, $\|1_{M_n}\|_{p/2}^{p/2}=n$ and $\|f_j\|_{p/2}=1$. Therefore,
\[
 \inf_{\substack{x\in(K^{p/2})_+\\\|x\|_{p/2}=1}}\|Tx\|_{p/2}^{p/2}
 \le \frac1n\E_u\sum_{j=1}^n\|Tf_j\|_{p/2}^{p/2}
 \le \Gamma(p/2+1)n^{1-p/2}\|T\|^{p/2}\longrightarrow0.
\]
This proves the assertion.
\end{proof}

For a finite von Neumann algebra $\V$ with a faithful normal tracial
state, denote by $\mathfrak P(\V)$ the collection of all finite families
of mutually orthogonal projections in $\V$ whose sum is $1_\V$.

\begin{lemma}\label{partition}
Suppose that $(\V,Z)$ is either $(L^\infty(0,1),S^{p/2})$ or $(R,L^{p/2}(S^{p/2}))$.
For every bounded positive linear operator $T:L^{p/2}(\V)\to Z$, we have
\begin{equation}\label{inf}
 \inf_{\PP\in\mathfrak P(\V)}\sum_{f\in\PP}\|Tf\|_{p/2}^{p/2}=0.
\end{equation}
\end{lemma}

\begin{proof}
Let $\pi_m$ be the orthogonal projection onto the span of the first
$m$ vectors of the standard basis of $\ell^2$. For $Z=L^{p/2}(S^{p/2})$,
we identify $\pi_m$ with the corresponding constant function $1\otimes\pi_m$.
Set $h\coloneqq T(1_\V)$. By \eqref{sum} and \cite[Theorem~5.5.12]{DPS},
for every $\PP\in\mathfrak P(\V)$ we have
\[
 \sum_{f\in\PP}\|\pi_m^\perp (Tf)\pi_m^\perp\|_{p/2}^{p/2}
 \le \|\pi_m^\perp h\pi_m^\perp\|_{p/2}^{p/2}
 \longrightarrow 0 \quad\text{as } m\to\infty.
\]
Hence, by \eqref{compression}, it suffices to show that for each fixed $m$ we have
\begin{equation}\label{head}
 \inf_{\PP\in\mathfrak P(\V)}
 \sum_{f\in\PP}\|\pi_m(Tf)\pi_m\|_{p/2}^{p/2}=0.
\end{equation}

Suppose first that $\V=L^\infty(0,1)$ and $Z=S^{p/2}$. Let
$f_j\coloneqq \one_{((j-1)/n,j/n)}$ and $z_j\coloneqq \pi_m(Tf_j)\pi_m$, $1\le j\le n$.
Then $\|z_j\|_\infty\le\|z_j\|_{p/2}\le\|T\|\|f_j\|_{p/2}=\|T\|n^{-2/p}$.
Hence, we obtain
\[
 \sum_{j=1}^n\|z_j\|_{p/2}^{p/2}
 \le \max_{1\le j\le n}\|z_j\|_\infty^{p/2-1}
     \sum_{j=1}^n\Tr(z_j)
 \quad\overset{\mathclap{T(\sum_j f_j)=T(1_\V)=h}}{\le}\qquad
 \|T\|^{p/2-1}n^{2/p-1}\Tr(\pi_m h\pi_m).
\]
Letting $n\to\infty$ gives \eqref{head}.

Suppose now that $\V=R$ and $Z=L^{p/2}(S^{p/2})$. For $n=2^k$, we identify
$M_n$ with a unital $*$-subalgebra of $R$. The restriction of the
trace of $R$ to $M_n$ is the normalized trace. In particular,
$1_{M_n}=1_R$ and $\|1_{M_n}\|_{p/2}=1$. For each $u\in\U(M_n)$, set
\[
 f_j(u)\coloneqq ue_{jj}u^*,\quad 1\le j\le n,\qquad
 \PP_u\coloneqq\{f_j(u):1\le j\le n\}.
\]
Since $\PP_u\in\mathfrak P(R)$, the infimum in \eqref{head} is bounded
above by the sum over $\PP_u$ for every $u\in\U(M_n)$. Averaging over
$u$ with respect to $\mu_n$ and applying Lemma~\ref{moment} to the
operator $a\mapsto\pi_m(Ta)\pi_m$ on $M_n$, we obtain
\[
 \begin{aligned}
 \inf_{\PP\in\mathfrak P(R)}
   \sum_{f\in\PP}\|\pi_m(Tf)\pi_m\|_{p/2}^{p/2}\;\;
 &\le\quad \E_u\sum_{j=1}^n
   \|\pi_m(Tf_j(u))\pi_m\|_{p/2}^{p/2}\\
 &\overset{\mathclap{\text{Lemma~\ref{moment}}}}{\le}\quad
   \Gamma(p/2+1)n^{1-p/2}m^{p/2-1}\|\pi_m h\pi_m\|_{p/2}^{p/2}\\
 &\le\quad
   \Gamma(p/2+1)n^{1-p/2}m^{p/2-1}\|h\|_{p/2}^{p/2}.
 \end{aligned}
\]
For fixed $m$, the right-hand side tends to zero as $n=2^k\to\infty$.
This proves \eqref{head} and completes the proof.
\end{proof}

Below, we consider a lower bound for the second component of a positive
operator into the direct sum $Z\oplus_{p/2}L^{p/2}(\N)$.

\begin{lemma}\label{direct}
Let $(\V,Z)$ be as in Lemma~\ref{partition} and let $\M$ and $\N$
be semifinite von Neumann algebras. Suppose that
\[
 \Phi\coloneqq (\Phi_1,\Phi_2):L^{p/2}(\V\barot\M)\longrightarrow Z\oplus_{p/2} L^{p/2}(\N)
\]
is a bounded positive linear operator such that
$\|\Phi(a)\|_{p/2}\ge c\|a\|_{p/2}$ for every $a\in L^{p/2}(\V\barot\M)_+$,
where $c>0$. Then
\begin{equation}\label{second}
 \|\Phi_2(1_\V\otimes x)\|_{p/2}\ge c\|x\|_{p/2},\qquad x\in L^{p/2}(\M)_+.
\end{equation}
\end{lemma}

\begin{proof}
Fix $x\in L^{p/2}(\M)_+$. Define $T_x:L^{p/2}(\V)\to Z$ by setting
$T_x(a)\coloneqq \Phi_1(a\otimes x)$. Then $T_x$ is positive and
$\|T_x\|\le\|\Phi_1\|\|x\|_{p/2}$. For any $\PP\in\mathfrak P(\V)$,
we have
\begin{align*}
 c^{p/2}\|x\|_{p/2}^{p/2}
 &=c^{p/2}\sum_{f\in\PP}\|f\otimes x\|_{p/2}^{p/2}\\
 &\le\sum_{f\in\PP}\|T_x(f)\|_{p/2}^{p/2}+
       \sum_{f\in\PP}\|\Phi_2(f\otimes x)\|_{p/2}^{p/2}\\
 &\overset{\mathclap{\text{\eqref{sum}}}}{\le}\;
       \sum_{f\in\PP}\|T_x(f)\|_{p/2}^{p/2}+
       \|\Phi_2(1_\V\otimes x)\|_{p/2}^{p/2}.
\end{align*}
Taking the infimum over
$\PP\in\mathfrak P(\V)$ and applying Lemma~\ref{partition} to $T_x$
gives \eqref{second}.
\end{proof}

\section{\texorpdfstring{Isomorphic embeddings of hyperfinite semifinite $L^p$-spaces}{Isomorphic embeddings of hyperfinite semifinite Lp-spaces}}\label{proofs}

Let $2<p<\infty$. Set $\D\coloneqq \prod_{k\ge1}M_k$.
We equip $\D$ with the sum of the canonical
matrix traces, so that $L^r(\D)=K^r$ for $1\le r<\infty$.

\begin{proof}[Proof of Theorem~\ref{finite-summand}]
Suppose that one of the embeddings excluded by \eqref{typeI} and
\eqref{typeII} exists. Since $L^p(L^\infty(0,1)\barot B(\ell^2))=L^p(S^p)$,
the embedding takes one of the following two forms
\begin{align*}
 T&:L^p(L^\infty(0,1)\barot B(\ell^2))\longrightarrow L^p(B(\ell^2)\oplus\N),\\
 T&:L^p(R\barot B(\ell^2))\longrightarrow
 L^p((L^\infty(0,1)\barot B(\ell^2))\oplus\N).
\end{align*}
Here each direct sum of von Neumann algebras is equipped with
the sum of the traces.
Choose $c>0$ such that $\|Ty\|_p\ge c\|y\|_p$ for every $y$ in the
domain of $T$.

Both $L^\infty(0,1)\barot B(\ell^2)$ and $R\barot B(\ell^2)$ are
hyperfinite and semifinite,
and both direct sums are semifinite. Thus, Proposition~\ref{positive-map}
applied to $T$ yields a bounded positive linear operator
\[
 \Phi\coloneqq(\Phi_1,\Phi_2):L^{p/2}(\V\barot B(\ell^2))
 \longrightarrow Z\oplus_{p/2}L^{p/2}(\N),
\]
where the pairs $(\V,Z)$ corresponding to \eqref{typeI} and
\eqref{typeII} are $(L^\infty(0,1),S^{p/2})$ and $(R,L^{p/2}(S^{p/2}))$,
respectively. By \eqref{cone}, we have
\[
 \|\Phi(a)\|_{p/2}\ge\frac{c^2}{B_p^2}\|a\|_{p/2},
 \qquad a\in L^{p/2}(\V\barot B(\ell^2))_+.
\]
Applying Lemma~\ref{direct} to $\Phi$ with $\M=B(\ell^2)$, we obtain
\[
 \|\Phi_2(1_\V\otimes x)\|_{p/2}\ge\frac{c^2}{B_p^2}\|x\|_{p/2},
 \qquad x\in(S^{p/2})_+.
\]
This contradicts Lemma~\ref{finite} applied to the bounded positive
linear operator $x\mapsto\Phi_2(1_\V\otimes x)$ from $S^{p/2}$
into $L^{p/2}(\N)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
We first consider the three cases in \cite[Problem~10.10]{PX}.

\textbf{Step 1. \boldmath$L^p(K^p)\nemb S^p\oplus L^p$.}
Suppose, on the contrary, that such an embedding exists.
By Proposition~\ref{positive-map}, there is a bounded positive linear
operator from $L^{p/2}(K^{p/2})$ into
$S^{p/2}\oplus_{p/2} L^{p/2}$ which is
bounded below on the positive cone. Applying Lemma~\ref{direct} with
$\V=\N=L^\infty(0,1)$, $\M=\D$ and $Z=S^{p/2}$, we obtain a bounded
positive linear operator
from $K^{p/2}$ into $L^{p/2}$ which is bounded below on $(K^{p/2})_+$.
This contradicts Corollary~\ref{K}.

\textbf{Step 2. \boldmath$L^p(S^p)\nemb S^p\oplus L^p(K^p)$.}
By \eqref{typeI} with $\N=R$, we have
\[
 L^p(S^p)\nemb S^p\oplus L^p(R).
\]
The assertion now follows from the embeddings
(see \cite[proof of Theorem~5.2]{HRS})
\[
 L^p(K^p)\emb L^p(L^p(R))
 =L^p(L^\infty(0,1)\barot R)\emb L^p(R\barot R)\cong L^p(R).
\]

\textbf{Step 3. \boldmath$L^p(R)\nemb L^p(S^p)$.}
If $L^p(R)\emb L^p(S^p)$, Proposition~\ref{positive-map}
yields a bounded positive linear operator $T:L^{p/2}(R)\to L^{p/2}(S^{p/2})$
and a constant $c>0$ such that
\[
 \|Tx\|_{p/2}\ge c\|x\|_{p/2},\qquad x\in L^{p/2}(R)_+.
\]
For every $\PP\in\mathfrak P(R)$ we then have
\[
 \sum_{f\in\PP}\|Tf\|_{p/2}^{p/2}\ge c^{p/2}\sum_{f\in\PP}\tau(f)=c^{p/2},
\]
contrary to Lemma~\ref{partition}.

\textbf{Step 4. Completely isometric embeddings.}
Equip the spaces in Figure~\ref{fig} with their canonical operator space
structures (see \cite[Chapters~1--3]{Pisier}).
The argument in \cite[proof of Theorem~5.2]{HRS} applies
also to $2<p<\infty$ and yields a completely isometric embedding
for each arrow in Figure~\ref{fig}.

\textbf{Step 5. Reduction to seven non-embeddings.}
For vertices $V,W$ in Figure~\ref{fig}, write $V\le W$ if $V=W$
or there is a directed path from $V$ to $W$.
For each $X$ in the left column below, $Y_X$ is the largest vertex
$Y$ such that $X\not\le Y$.
\begin{equation}\label{table}
\begin{array}{c|c}
 X&Y_X\\ \hline
 K^p& L^p\\
 L^p& S^p\\
 S^p& L^p(R)\\
 L^p(K^p)& S^p\oplus L^p\\
 L^p(S^p)& S^p\oplus L^p(R)\\
 L^p(R)& L^p(S^p)\\
 L^p(R\barot B(\ell^2))& L^p(S^p)\oplus L^p(R)
\end{array}
\end{equation}
By inspection of Figure~\ref{fig}, it suffices to prove that
$X\nemb Y_X$ for each of the seven pairs in \eqref{table}.

\textbf{Step 6. Verifications of the seven non-embeddings.}
The first three non-embeddings
\[
 K^p\nemb L^p,\qquad L^p\nemb S^p,\qquad S^p\nemb L^p(R)
\]
follow from \cite{McCarthy}, \cite[Theorem~6]{AL} and \cite{S},
respectively (see also \cite[p.~1507]{PX}).
They also follow from Proposition~\ref{positive-map} combined with
Corollary~\ref{K}, Lemma~\ref{partition} (with $\V=L^\infty(0,1)$) and
Lemma~\ref{finite}, respectively. The fourth and sixth were proved
in Steps~1 and~3, respectively. The fifth and seventh
follow from Theorem~\ref{finite-summand} with $\N=R$.
\end{proof}

\section{Isomorphic embeddings into semifinite \texorpdfstring{$L^p$}{Lp}-spaces}\label{sec:semifinite}

\begin{theorem}\label{thm:semifinite}
Let $2<p<\infty$ and let $\M$ and $\N$ be von Neumann algebras with
$\N$ semifinite. If $L^p(\M)\emb L^p(\N)$, then $\M$ is semifinite.
\end{theorem}

If $\M$ is not semifinite, then $L^p(\M)$ contains an isometric copy
of $L^p(S)$ for a hyperfinite type~$\mathrm{III}$ von Neumann algebra
$S$ of the form described below
(see \cite[Lemma~4.7 and the reductions on pp.~25--27]{HS}).
By Proposition~\ref{positive-map}, an isomorphic embedding of $L^p(S)$
into $L^p(\N)$ would yield a bounded positive linear operator from
$L^{p/2}(S)$ into $L^{p/2}(\N)$ bounded below on the positive cone.
We rule out such an operator in Proposition~\ref{prop:iii-cone}.

We use the discrete decomposition in \cite[Lemma~4.7]{HS}.
Let $B$ be a type~$\mathrm{II}_\infty$ von Neumann algebra with
a faithful normal semifinite trace $\tau$. Suppose that
$B\rtimes_\alpha\mathbb Z$ is of type~$\mathrm{III}$, where
$\alpha\in\operatorname{Aut}(B)$ satisfies
\begin{equation}\label{eq:iii-trace}
 \tau\circ\alpha\le\lambda\tau
\end{equation}
for some $0<\lambda<1$. Let $P\in B$ be a projection of full central
support with $\tau(P)=1$. Write
\begin{equation}\label{eq:iii-state}
 S\coloneqq P(B\rtimes_\alpha\mathbb Z)P,\qquad A\coloneqq PBP,\qquad
 \varphi\coloneqq(\tau\circ E_B)|_S,
\end{equation}
where $E_B$ is the canonical conditional expectation onto $B$.
Then $\varphi$ is a faithful normal state on $S$. Since $E_B$ is
$B$-bimodular and $\tau$ is tracial, $A$ is contained in the centralizer
\[
 S_\varphi\coloneqq\{a\in S:\varphi(ay)=\varphi(ya),\ y\in S\}.
\]
Let $u\in B\rtimes_\alpha\mathbb Z$ be the canonical unitary implementing
$\alpha$, so that $ubu^*=\alpha(b)$ for all $b\in B$.
Fix $1<r<\infty$ and let $h\coloneqq D_\varphi^{1/r}$, where
$D_\varphi\in L^1(S)_+$ represents $\varphi$, i.e.,
$\operatorname{tr}_S(D_\varphi y)=\varphi(y)$ for $y\in S$.
Since the modular group of $\varphi$ is implemented by
$D_\varphi^{it}$, every element of $A$ commutes with $D_\varphi$.
Hence, every element of $A$ commutes with $h$ (see \cite[Section~1.2]{HJX}).

The next lemma gives partial isometries with a common initial
projection whose final projections have widely differing traces.

\begin{lemma}\label{lem:iii-scales}
Let $0\ne e\in A$ be a projection, $n\ge 2$ and
$0<\eta<1$. There are partial isometries $v_1,\ldots,v_n\in S$
with common nonzero initial projection $q\in A$ and mutually
orthogonal final projections $f_i\in A$, $f_i\le e$, and positive
numbers $t_1,\ldots,t_n$ with $t_{i+1}\le\eta t_i$, such that
\begin{equation}\label{eq:iii-scales}
 \tau(f_i)\le 2t_i\tau(q),\qquad
 v_i h v_i^*\le t_i^{-1/r} f_i h\qquad(1\le i\le n).
\end{equation}
\end{lemma}

\begin{proof}
\textbf{Step 1. The choice of $t_i$.}
We claim that for each nonzero central projection $z\in B$, there are
arbitrarily large integers $k>0$ such that $z\alpha^{-k}(z)\ne0$.
Indeed, otherwise, we could take the largest such $k\ge0$, allowing $k=0$, and set
$w\coloneqq z\alpha^{-k}(z)\le z$. For $j>0$,
\[
 w\alpha^{-j}(w)\le z\alpha^{-(k+j)}(z)=0.
\]
The same vanishing holds for $j<0$. Since $w$ is central in $B$,
it follows that
$w(B\rtimes_\alpha\mathbb Z)w=wBw$, a nonzero semifinite corner.
This is impossible in the type~$\mathrm{III}$ algebra $B\rtimes_\alpha\mathbb Z$.

Let $c_B(e)$ denote the central support of $e$ in $B$.
Choose $l$ with $2\lambda^l\le\eta$.
Starting with $k_1\coloneqq 0$ and $z_1\coloneqq c_B(e)$, apply the preceding
observation to $z_i$ to choose $k_{i+1}\ge k_i+l$ with
$z_{i+1}\coloneqq z_i\alpha^{-k_{i+1}}(z_i)\ne0$.
Thus, $0\ne z_n\le\bigwedge_{i=1}^n\alpha^{-k_i}(c_B(e))$ for every $n\ge 2$.

By the Radon--Nikodym theorem \cite[Theorem~5.12]{PT}, for each
$k\ge0$ there is a unique positive self-adjoint operator $d_k$
affiliated with $B$ such that
\begin{equation}\label{eq:iii-radon-nikodym}
 \tau(\alpha^k(b))=\tau(d_k b),\qquad b\in B_+.
\end{equation}
Here, $d_k$ is affiliated with the center of $B$
by \cite[Theorem~5.4, p.~67]{PT}.
Since $\tau\circ\alpha^k$ is faithful and dominated by
$\lambda^k\tau$ (see \eqref{eq:iii-trace}), we have
$s(d_k)=1$ and $0\le d_k\le\lambda^k1$.
Moreover, $d_0=1$ and
$d_{k+j}\le\lambda^j d_k$ for $k,j\ge0$, since
$\tau(\alpha^{k+j}(b))\le\lambda^j\tau(\alpha^k(b))$ for $b\in B_+$.

For $1\le i\le n$, consider the dyadic spectral projections
\[
 p_{i,m}\coloneqq\one_{(2^{-m-1},\,2^{-m}]}(d_{k_i}),
 \qquad m=0,1,\ldots.
\]
These projections are central. Since $0\le d_{k_i}\le 1$, we have
for each $i$
\[
 \sum_{m=0}^{\infty}p_{i,m}
 =\sum_{m=0}^{\infty}\one_{(2^{-m-1},\,2^{-m}]}(d_{k_i})
 =\one_{(0,1]}(d_{k_i})=s(d_{k_i})=1,
\]
where the series converge in the strong operator topology.
Starting with $z^{(0)}\coloneqq z_n$, choose $m_1,\ldots,m_n$
successively so that
\[
 0\ne z^{(i)}\coloneqq z^{(i-1)}p_{i,m_i}\le z^{(i-1)},
 \qquad 1\le i\le n.
\]
This is possible since $z^{(i-1)}=\sum_{m=0}^\infty z^{(i-1)}p_{i,m}$.
Thus, $z\coloneqq z^{(n)}$ is a nonzero central projection in $B$ satisfying $z\le z_n$.

Set $t_i\coloneqq 2^{-m_i-1}$. Since $z\le z^{(i)}\le p_{i,m_i}$, we have
\begin{equation}\label{eq:iii-dyadic-bounds}
 t_i z\le d_{k_i}z\le 2t_i z,\qquad 1\le i\le n.
\end{equation}
For $1\le i<n$, the choice $k_{i+1}-k_i\ge l$ gives
\[
 t_{i+1}z\le d_{k_{i+1}}z
 \overset{d_{k+j}\le\lambda^j d_k}{\le}
 \lambda^{k_{i+1}-k_i}d_{k_i}z
 \le\lambda^l d_{k_i}z\le 2\lambda^l t_i z.
\]
Since $z\ne0$, it follows that
$t_{i+1}\le 2\lambda^l t_i\overset{2\lambda^l\le\eta}{\le}\eta t_i$.

\textbf{Step 2. Construction of the partial isometries.}
Since $A$ is of type~$\mathrm{II}_1$, we can write $e=\sum_{i=1}^n e_i$
as a sum of mutually orthogonal equivalent projections $e_i\in A$
\cite[Lemma~6.5.6, p.~426]{KR}.
Since $e_1,\ldots,e_n$ are equivalent in $B$ and sum to $e$, we have
$c_B(e_1)=\cdots=c_B(e_n)=c_B(e)$ \cite[III.1.1.5]{Blackadar}.

We claim that there is a nonzero projection $q\le ze$ with
$q\precsim_B\alpha^{-k_i}(e_i)$ for every $i$.
Set $q_0\coloneqq ze\ne0$ (since $0\ne z\le z_n\le z_1=c_B(e)$).
For $x\in B$, let $\ell(x)$ and $r(x)$ denote the range and initial
projections of $x$, respectively.

For $i=1,\ldots,n$, suppose that we have chosen a nonzero projection
$q_{i-1}\le ze$. By Step~1,
\[
 0\ne c_B(q_{i-1})\le z\le z_n
 \le\bigwedge_{j=1}^n\alpha^{-k_j}(c_B(e))
 \le\alpha^{-k_i}(c_B(e))
 =c_B(\alpha^{-k_i}(e_i)).
\]
Thus, $\alpha^{-k_i}(e_i)Bq_{i-1}\ne\{0\}$ by \cite[III.1.1.5]{Blackadar}.
Choose $0\ne x_i\in\alpha^{-k_i}(e_i)Bq_{i-1}$ and set
$q_i\coloneqq r(x_i)$. Then
\[
 0\ne q_i\le q_{i-1},\qquad
 q_i=r(x_i)\sim_B\ell(x_i)\le\alpha^{-k_i}(e_i).
\]
Taking $q\coloneqq q_n\le ze$, we obtain
$0\ne q\le q_i\precsim_B\alpha^{-k_i}(e_i)$ for every $1\le i\le n$.

Applying $\alpha^{k_i}$, we obtain $\alpha^{k_i}(q)\precsim_B e_i$.
Hence, we can choose partial isometries $w_i\in B$ with
\begin{align}
 f_i&\coloneqq w_iw_i^*\le e_i,\label{eq:iii-w-range}\\
 w_i^*w_i&=\alpha^{k_i}(q).\label{eq:iii-w-initial}
\end{align}
Recall that $u$ is the canonical unitary in $B\rtimes_\alpha\mathbb Z$
satisfying $ubu^*=\alpha(b)$ for all $b\in B$. In particular,
\[
 u^{k_i}qu^{-k_i}=\alpha^{k_i}(q)=w_i^*w_i.
\]
Set $v_i\coloneqq w_i u^{k_i}q$. Then
\begin{align*}
 v_i^*v_i&=qu^{-k_i}w_i^*w_i u^{k_i}q
 =qu^{-k_i}\alpha^{k_i}(q)u^{k_i}q=q,\\
 v_iv_i^*&=w_i u^{k_i}qu^{-k_i}w_i^*=w_iw_i^*=f_i.
\end{align*}
Since $q\le ze\le e\overset{e\in A=PBP}{\le}P$ and $f_i\le e_i\le e\le P$, we have
$q=PqP\in A$ and $v_i=Pv_iP\in S$. The mutual orthogonality
of the $f_i$~$(\le e_i)$ gives $v_i^*v_j=\delta_{ij}q$. Moreover,
\[
 \tau(f_i)\overset{\text{\eqref{eq:iii-w-range}}}{=}\tau(w_iw_i^*)
 \overset{\text{\eqref{eq:iii-w-initial}}}{=}\tau(\alpha^{k_i}(q))
 \overset{\text{\eqref{eq:iii-radon-nikodym}}}{=}\tau(d_{k_i}q)
 \overset{\text{\eqref{eq:iii-dyadic-bounds}},\,q\le z}{\le}2t_i\tau(q).
\]

\textbf{Step 3. The estimate for $v_i h v_i^*$.}
Set $b_i\coloneqq\alpha^{k_i}(d_{k_i}^{-1}z)f_i$, where the inverse
is taken on $z$.
Since $\alpha^{k_i}(d_{k_i}^{-1}z)\in Z(B)$ and $f_i\le P$, we have $b_i\in A$.
By \eqref{eq:iii-dyadic-bounds}, $0\le b_i\le t_i^{-1}f_i$.
Fix an arbitrary $y\in S_+$ and set $b\coloneqq\alpha^{-k_i}(w_i^*E_B(y)w_i)$.
By \eqref{eq:iii-w-initial}, $w_i^*E_B(y)w_i\in\alpha^{k_i}(q)B\alpha^{k_i}(q)$.
Hence, $b\in qBq$. Since $q\le z$, we have $zb=b$.
Recall that $E_B$ is $B$-bimodular and satisfies the covariance relation
$E_B(u^{-k}xu^k)=\alpha^{-k}(E_B(x))$ for $x\in B\rtimes_\alpha\mathbb Z$
and $k\in\mathbb Z$ (see \cite[(1.1) and (1.8)]{HJX}).
Since $v_i=w_i u^{k_i}q$, we have
\[
\begin{array}{@{}rcl@{}}
 E_B(v_i^*yv_i) & = & E_B(qu^{-k_i}w_i^*yw_i u^{k_i}q)\\[4pt]
 & \overset{q\in B}{=}
 & qE_B(u^{-k_i}w_i^*yw_i u^{k_i})q\\[4pt]
 & \overset{\text{covariance}}{=}
 & q\alpha^{-k_i}\big(E_B(w_i^*yw_i)\big)q\\[4pt]
 & \overset{w_i\in B}{=}
 & q\alpha^{-k_i}\big(w_i^*E_B(y)w_i\big)q\;=\;qbq\;=\;b.
\end{array}
\]
Thus, we obtain
\[
\begin{array}{@{}rcl@{}}
 \varphi(v_i^*yv_i) & \overset{\text{\eqref{eq:iii-state}}}{=}
 & \tau\big(E_B(v_i^*yv_i)\big)=\tau(b)\\[4pt]
 & \overset{\text{\eqref{eq:iii-radon-nikodym}},\,b=zb}{=}
 & \tau\big(\alpha^{k_i}(d_{k_i}^{-1}zb)\big)\\[4pt]
 & = & \tau\big(\alpha^{k_i}(d_{k_i}^{-1}z)w_i^*E_B(y)w_i\big)\\[4pt]
 & \overset{\alpha^{k_i}(d_{k_i}^{-1}z)\in Z(B)}{=}
 & \tau\big(b_i E_B(y)\big)=\varphi(b_i y).
\end{array}
\]
Since $\varphi(x)=\operatorname{tr}_S(D_\varphi x)$ for all $x\in S$
and $b_i$ commutes with $D_\varphi$ (see the discussion before
Lemma~\ref{lem:iii-scales}), it follows that
$v_iD_\varphi v_i^*=b_iD_\varphi$ in $L^1(S)$.
Since $q=v_i^*v_i\in A$ and $b_i\in A$, both belong to $S_\varphi$
(see the discussion before Lemma~\ref{lem:iii-scales}). Hence, we obtain
\[
 v_i h v_i^*=(v_iD_\varphi v_i^*)^{1/r}
 =(b_iD_\varphi)^{1/r}=b_i^{1/r}h\le t_i^{-1/r}f_i h.
\]
This proves \eqref{eq:iii-scales}.
\end{proof}

\begin{proposition}\label{prop:iii-cone}
Let $S$ be as above, let $\N$ be a semifinite von Neumann algebra
equipped with a faithful normal semifinite trace $\sigma$ and let
$1<r<\infty$. If $\Phi:L^r(S)\to L^r(\N,\sigma)$ is a bounded
positive linear operator, then
\[
 \inf\{\|\Phi(a)\|_r:a\in L^r(S)_+,\ \|a\|_r=1\}=0.
\]
\end{proposition}

\begin{proof}
Without loss of generality, we may assume that $\|\Phi\|=1$.
Set $H\coloneqq\Phi(h)$, where $h=D_\varphi^{1/r}$.
We shall use \eqref{sum} and \eqref{compression} with $p/2$ replaced
by $r$. Note that both \eqref{sum} and \eqref{compression} hold
without any separability assumption.

\textbf{Step 1.}
Fix $\delta>0$. Choose $L>1$ so that
$E\coloneqq\one_{[L^{-1},L]}(H)$ satisfies
\begin{equation}\label{eq:iii-truncation}
 \sigma(E)<\infty,\quad \|EHE\|_\infty\le L,\quad
 \|E^\perp H E^\perp\|_r^r<\delta/4.
\end{equation}
Choose $C>4\sigma(EHE)$.
We claim that there exists a nonzero projection $e\in A$ such that
for every projection $f\le e$ in $A$,
\begin{equation}\label{eq:iii-corner}
 \sigma(E\Phi(fh)E)\le C\tau(f),\qquad
 \|E^\perp\Phi(fh)E^\perp\|_r^r\le\delta\tau(f).
\end{equation}
Indeed, choose a maximal orthogonal family $\mathcal F$ of projections in $A$
such that for each $f\in\mathcal F$, at least one of the inequalities
in \eqref{eq:iii-corner} fails. For every finite subfamily $F\subseteq\mathcal F$,
$0\le\sum_{f\in F}fh\le h$, since each $f\in A$ commutes with $h$
(see the discussion before Lemma~\ref{lem:iii-scales}).

For $j=1,2$, let $\mathcal F_j$ consist of those $f\in\mathcal F$ for which
the $j$th inequality in \eqref{eq:iii-corner} fails.
For every nonempty finite $F\subseteq\mathcal F_1$, the linearity and
positivity of $\Phi$ give
\[
 C\sum_{f\in F}\tau(f)
 <\sum_{f\in F}\sigma\big(E\Phi(fh)E\big)
 =\sigma\Big(E\Phi\Big(\sum_{f\in F}fh\Big)E\Big)
 \le\sigma\big(E\Phi(h)E\big)=\sigma(EHE).
\]
For every nonempty finite $F\subseteq\mathcal F_2$, we obtain
\begin{align*}
 \delta\sum_{f\in F}\tau(f)
 &<\sum_{f\in F}\|E^\perp\Phi(fh)E^\perp\|_r^r
 \overset{\text{\eqref{sum}}}{\le}\Big\|\sum_{f\in F}E^\perp\Phi(fh)E^\perp\Big\|_r^r\\
 &=\Big\|E^\perp\Phi\Big(\sum_{f\in F}fh\Big)E^\perp\Big\|_r^r
 \overset{\text{\eqref{order}}}{\le}\|E^\perp H E^\perp\|_r^r.
\end{align*}
Taking suprema over the finite subfamilies of $\mathcal F_1$ and
$\mathcal F_2$, respectively, we obtain
\[
 \sum_{f\in\mathcal F_1}\tau(f)\le\frac{\sigma(EHE)}{C}
 \overset{C>4\sigma(EHE)}{<}\frac14,
 \qquad
 \sum_{f\in\mathcal F_2}\tau(f)\le
 \frac{\|E^\perp H E^\perp\|_r^r}{\delta}
 \overset{\text{\eqref{eq:iii-truncation}}}{<}\frac14.
\]
Thus, $e\coloneqq P-\sum_{f\in\mathcal F}f$ is the desired nonzero projection.

\textbf{Step 2.}
For given $n\ge2$ and $0<\eta<1$, apply Lemma~\ref{lem:iii-scales} to $e$.
Put $m\coloneqq\tau(q)>0$ and
\[
 X_{ij}\coloneqq v_i h v_j^*,\qquad
 A_i\coloneqq E\Phi(X_{ii})E,\qquad
 B_{ij}\coloneqq E\Phi(X_{ij}+X_{ji})E\quad(i\ne j).
\]
Since $q$ commutes with $h$, we have $X_{ij}^* X_{ij}=X_{jj}^2$.
Writing $\operatorname{tr}_S$ for the canonical functional on $L^1(S)$,
we obtain
\[
 \|X_{ij}\|_r^r
 \overset{|X_{ij}|=X_{jj}=v_j h v_j^*}{=}
 \operatorname{tr}_S(v_j D_\varphi v_j^*)
 =\varphi(q)
 \overset{\text{\eqref{eq:iii-state}}}{=}\tau(E_B(q))
 \overset{q\in B}{=}\tau(q)=m.
\]
In particular,
\begin{equation}\label{eq:iii-r-norms}
 \|A_i\|_r\le\|\Phi(X_{ii})\|_r\le\|X_{ii}\|_r=m^{1/r}.
\end{equation}
Since $0\le X_{ii}
\overset{\text{\eqref{eq:iii-scales}}}{\le}t_i^{-1/r} f_i h
\overset{f_i h=h f_i}{\le}t_i^{-1/r}h$,
it follows from the positivity of $\Phi$ that
\[
\begin{aligned}
 0\le A_i
 &\le t_i^{-1/r}E\Phi(f_i h)E\le t_i^{-1/r}EHE,\\
 0\le E^\perp\Phi(X_{ii})E^\perp
 &\le t_i^{-1/r}E^\perp\Phi(f_i h)E^\perp.
\end{aligned}
\]
Since $f_i\in A$ and $f_i\le e$, we may apply \eqref{eq:iii-corner}
with $f=f_i$. We obtain
\begin{equation}\label{eq:iii-bounds}
\begin{gathered}
 \|A_i\|_\infty
 \le t_i^{-1/r}\|EHE\|_\infty
 \overset{\text{\eqref{eq:iii-truncation}}}{\le}L t_i^{-1/r},\\
 \|A_i\|_1
 =\sigma(A_i)\le t_i^{-1/r}\sigma\big(E\Phi(f_i h)E\big)
 \overset{\text{\eqref{eq:iii-corner}}}{\le}C t_i^{-1/r}\tau(f_i)
 \overset{\text{\eqref{eq:iii-scales}}}{\le}C t_i^{-1/r}\cdot 2t_i\tau(q)
 =2Cm t_i^{1-1/r},\\
 \|E^\perp\Phi(X_{ii})E^\perp\|_r^r
 \overset{\text{\eqref{order}}}{\le}
 t_i^{-1}\|E^\perp\Phi(f_i h)E^\perp\|_r^r
 \overset{\text{\eqref{eq:iii-corner}}}{\le}\delta t_i^{-1}\tau(f_i)
 \overset{\text{\eqref{eq:iii-scales}}}{\le}\delta t_i^{-1}\cdot 2t_i\tau(q)
 =2\delta m.
\end{gathered}
\end{equation}
Fix $i>j$ and put $b\coloneqq B_{ij}$. For every $s>0$,
\[
\begin{aligned}
 0&\le E\Phi\big((s^{1/2}v_i\mp s^{-1/2}v_j)h
                  (s^{1/2}v_i\mp s^{-1/2}v_j)^*\big)E\\
  &=E\Phi\big(sX_{ii}+s^{-1}X_{jj}\mp(X_{ij}+X_{ji})\big)E=sA_i+s^{-1}A_j\mp b.
\end{aligned}
\]
Hence,
\begin{equation}\label{eq:iii-order}
 \pm b\le sA_i+s^{-1}A_j.
\end{equation}
Letting $b_\pm=\tfrac12(|b|\pm b)$, we have
\begin{equation}\label{eq:iii-holder}
\begin{aligned}
 \|b\|_r^r
 &=\sigma(b_+^r)+\sigma(b_-^r)
 =\sigma(b_+^{r-1}b)+\sigma\big(b_-^{r-1}(-b)\big)\\
 &\overset{\mathclap{\text{\eqref{eq:iii-order}}}}{\le}\quad
 \inf_{s>0}\sigma\big((b_+^{r-1}+b_-^{r-1})(sA_i+s^{-1}A_j)\big)\\
 &=\inf_{s>0}\big(s\sigma(|b|^{r-1}A_i)+s^{-1}\sigma(|b|^{r-1}A_j)\big)\\
 &=2\big(\sigma(|b|^{r-1}A_i)\sigma(|b|^{r-1}A_j)\big)^{1/2}\\
 &\overset{\mathclap{\text{H\"older}}}{\le}\quad
 2\Big[\big(\|b\|_\infty^{r-1}\|A_i\|_1\big)
       \big(\|b\|_r^{r-1}\|A_j\|_r\big)\Big]^{1/2}.
\end{aligned}
\end{equation}
It follows from \eqref{eq:iii-bounds} and \eqref{eq:iii-order} that
\[
 \|b\|_\infty
 \le L\inf_{s>0}\big(s t_i^{-1/r}+s^{-1}t_j^{-1/r}\big)
 =2L(t_i t_j)^{-1/(2r)}.
\]
Without loss of generality, we assume that $b\ne0$.
We obtain
\[
\begin{aligned}
 \|b\|_r^{r+1}
 \overset{\text{\eqref{eq:iii-holder}}}{\le}4\|b\|_\infty^{r-1}\|A_i\|_1\|A_j\|_r\qquad
 &\overset{\mathclap{\text{\eqref{eq:iii-r-norms}, \eqref{eq:iii-bounds}}}}{\le}\qquad
 4\big(2L(t_i t_j)^{-1/(2r)}\big)^{r-1}
 \cdot 2Cm t_i^{1-1/r}\cdot m^{1/r}\\
 &=8C(2L)^{r-1}m^{1+1/r}
 \Big(\frac{t_i}{t_j}\Big)^{(r-1)/(2r)}.
\end{aligned}
\]
Since $t_i/t_j\le\eta$ for $i>j$, taking the $(r+1)$st root yields
\begin{equation}\label{eq:iii-off}
 \|B_{ij}\|_r\le K m^{1/r}\eta^{(r-1)/(2r(r+1))},
\end{equation}
where $K\coloneqq\big(8C(2L)^{r-1}\big)^{1/(r+1)}$ is independent of
$q$, $n$ and $\eta$.

\textbf{Step 3.}
Set
\[
 v\coloneqq \frac1{\sqrt n}\sum_{i=1}^n v_i,\qquad
 Y\coloneqq vhv^*=\frac1n\sum_{i,j=1}^n X_{ij}\in L^r(S)_+.
\]
Since $v_i^*v_j=0$ for $i\ne j$, we have
$v^*v=n^{-1}\sum_i v_i^*v_i\overset{v_i^*v_i=q}{=}q$.
As $q$ commutes with $h$, we have
$Y^r=(vhv^*)^r=vh^rv^*=vD_\varphi v^*$, and therefore,
\[
 \|Y\|_r^r=\operatorname{tr}_S(vD_\varphi v^*)
 =\operatorname{tr}_S(D_\varphi v^*v)
 =\operatorname{tr}_S(D_\varphi q)=\varphi(q)
 \overset{\text{\eqref{eq:iii-state}}}{=}\tau(E_B(q))
 \overset{q\in B}{=}\tau(q)=m.
\]
Thus, $\|Y\|_r=m^{1/r}>0$.

On the other hand, we have
\begin{equation}\label{eq:iii-split}
\begin{aligned}
 \frac{\|\Phi(Y)\|_r}{\|Y\|_r}
 &\overset{\mathclap{\text{\eqref{compression}}}}{\le}\quad
 \frac{2}{m^{1/r}}\Big(\|E\Phi(Y)E\|_r^r
 +\|E^\perp\Phi(Y)E^\perp\|_r^r\Big)^{1/r}\\
 &\le\quad \frac{2}{m^{1/r}}\Big(\|E\Phi(Y)E\|_r
 +\|E^\perp\Phi(Y)E^\perp\|_r\Big).
\end{aligned}
\end{equation}
We estimate the two terms on the right separately.

For the first term $\|E\Phi(Y)E\|_r$, note that the $X_{ii}$ have
mutually orthogonal supports. Hence,
\[
 \norm{\sum_{i=1}^n X_{ii}}_r
 =\Big(\sum_{i=1}^n\|X_{ii}\|_r^r\Big)^{1/r}
 \overset{\text{\eqref{eq:iii-r-norms}}}{=}(nm)^{1/r}.
\]
Since $\|\Phi\|=1$, the triangle inequality and \eqref{eq:iii-off} give
\begin{align*}
 \|E\Phi(Y)E\|_r
 &=\frac1n\norm{E\Phi\Big(\sum_{i=1}^n X_{ii}\Big)E
       +\sum_{1\le j<i\le n}B_{ij}}_r\\
 &\le \frac1n\norm{\sum_{i=1}^n X_{ii}}_r
       +\frac1n\sum_{1\le j<i\le n}\|B_{ij}\|_r\\
 &\le \frac1n(nm)^{1/r}
       +\frac1n\cdot\frac{n(n-1)}2 K m^{1/r}\eta^{(r-1)/(2r(r+1))}\\
 &=m^{1/r}\Big(n^{1/r-1}+\frac{n-1}{2}K\eta^{(r-1)/(2r(r+1))}\Big).
\end{align*}

For the second term $\|E^\perp\Phi(Y)E^\perp\|_r$, we use $h\ge0$ and
$\sum_i v_i=\sqrt n\,v$ to obtain
\begin{align*}
 \sum_i (v_i-v/\sqrt n)h(v_i-v/\sqrt n)^*
 &=\sum_i X_{ii}-\frac1{\sqrt n}\sum_i(v_i h v^*+v h v_i^*)+Y\\
 &=\sum_i X_{ii}-Y\ge0.
\end{align*}
By the triangle inequality and \eqref{eq:iii-bounds}, we have
\[
 \|E^\perp\Phi(Y)E^\perp\|_r
 \le \sum_{i=1}^n\|E^\perp\Phi(X_{ii})E^\perp\|_r
 \overset{\text{\eqref{eq:iii-bounds}}}{\le}n(2\delta m)^{1/r}.
\]

Substituting these two estimates into \eqref{eq:iii-split}, we obtain
\[
 \frac{\|\Phi(Y)\|_r}{\|Y\|_r}
 \le 2n^{1/r-1}+2n(2\delta)^{1/r}+(n-1)K\eta^{(r-1)/(2r(r+1))}.
\]
Here, $n\ge2$ and $\delta>0$ may be chosen independently.
The constant $K$ in \eqref{eq:iii-off} depends only on $r$ and the constants
$C$ and $L$ chosen in Step~1 for the given $\delta$.
In particular, $K$ is independent of $n$ and $\eta$.
Hence, since $a=Y/\|Y\|_r$ is positive and has norm $1$,
it follows from $r>1$ that
\[
 \inf\{\|\Phi(a)\|_r:a\in L^r(S)_+,\ \|a\|_r=1\}=0.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:semifinite}]
Suppose that $\M$ is not semifinite. As in the proof of Theorem~1.1
in \cite[p.~26]{HS}, we may reduce the problem to the case where
$\M$ is of type~$\mathrm{III}$ and has separable predual.

By \cite[Proposition~5.1]{HS}, $\M$ contains a
unital hyperfinite type~$\mathrm{III}$ von Neumann subalgebra
$\mathcal Q$ with separable predual which is the range of a faithful
normal conditional expectation. Thus, $L^p(\mathcal Q)$ embeds
isometrically into $L^p(\M)$ by \cite[(5.1.1)]{HS}.
By \cite[Lemma~4.7]{HS}, there exists a hyperfinite type~$\mathrm{III}$
algebra $S$ satisfying the hypotheses of Lemma~\ref{lem:iii-scales}
such that $L^p(S)$ embeds isometrically into $L^p(\mathcal Q)$.
Consequently,
\[
 L^p(S)\emb L^p(\mathcal Q)\emb L^p(\M)\emb L^p(\N).
\]
Applying Proposition~\ref{positive-map} to the composition, we obtain a
bounded positive linear operator $\Phi:L^{p/2}(S)\to L^{p/2}(\N)$
which is bounded below on $L^{p/2}(S)_+$. This contradicts
Proposition~\ref{prop:iii-cone} with $r=p/2$.
\end{proof}

\smallskip
\noindent\textbf{AI use statement.}
We used OpenAI Codex to help develop and check the proofs, locate
references, and draft and revise the manuscript in \LaTeX.
The authors revised and simplified the proofs and
proposed the current version of Proposition~\ref{positive-map} used in the last section.
We take full responsibility for the content of this paper.

\end{document}